\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{007}
\newcommand{\PLversion}{1.0.4}
\DeclareMathSizes{10}{10}{8}{7}
\DeclareMathSizes{10.95}{10.95}{8}{7}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\fi
\hypersetup{pdftitle={Difference Bases in Dihedral Groups of Prime-Square Rotation Order},pdfauthor={Troy Valiyaparampil},
  pdfsubject={A coset and transversal obstruction at odd prime squares, with an exact difference basis of size fifteen at order 98.},
  pdfkeywords={difference bases, dihedral groups, cyclic tilings, relative difference sets, MSC 05B10, 11B13, 20D60}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\title{Difference Bases in Dihedral Groups\\of Prime-Square Rotation Order}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\newcommand{\datatitle}[2]{\par\smallskip\refstepcounter{table}\label{#1}%
  \noindent{\normalfont\small\textbf{Table~\thetable.} #2\par}\smallskip}
\newcommand{\figtitle}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
  \noindent{\normalfont\small\textbf{Figure~\thefigure.} #2\par}\medskip}
\newcommand{\PLat}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\PLdot}[4]{\put(#1,#2){\PLpaint{#3}{\circle*{#4}}}}
\newcommand{\PLbar}[5]{\put(#1,#2){\PLpaint{#5}{\rule{#3pt}{#4pt}}}}
\begin{document}
\maketitle
\begin{abstract}
For every odd prime \(p\), a difference basis of the dihedral group
of order \(2p^2\) has at least \(2p+1\) elements. Equality in the
previous counting bound would force a factorization of
\(\Z/p^2\Z\) by two sets of size \(p\). The cyclotomic polynomial
\(\Phi_{p^2}\) forces one factor to be a coset of the subgroup of
order \(p\). The other factor would be a transversal whose differences cover
every element outside the subgroup, contrary to Hoffman's
telescoping sum. We give a \(15\)-element basis at order \(98\),
where the new lower bound is attained. Lean verifies the uniform
bound and the exact value at order \(98\).
\end{abstract}
\PLsubjects{difference bases, dihedral groups, cyclic tilings, relative difference sets}{05B10, 11B13, 20D60}

\section{Difference bases at prime-square rotation order}

A difference basis of a finite group \(G\) is a subset \(S\) with
\(SS^{-1}=G\), and \(\Delta(G)\) is the minimum size of such a subset.
Write \(D_{2n}\) for the dihedral group of order \(2n\). Banakh and
Gavrylkiv prove \(2\sqrt n\le\Delta(D_{2n})\) \cite[Corollary~3]{bg}.
Their lower bound follows by counting representations of reflections.
We examine the equality case at \(n=p^2\).

\begin{theorem}\label{thm:lower}
If \(p\) is an odd prime, then \(\Delta(D_{2p^2})\ge2p+1\).
\end{theorem}

\begin{proof}
Let \(R=\Z/p^2\Z\), and write the elements of \(D_{2p^2}\) as
\(r^a\) and \(sr^b\) for \(a,b\in R\), with \(s^2=1\) and
\(srs=r^{-1}\). The exponents of the rotations and reflections
in a difference basis \(S\) form subsets \(U,V\) of \(R\).
Both orders of a mixed pair give the reflection exponent \(b-a\).
Pairs within a single part give the rotation exponents in
\((U-U)\cup(V-V)\). Put \(A=-U\) and \(B=V\). Thus
\[
 A+B=R,\qquad (A-A)\cup(B-B)=R.
\]
Suppose \(|S|=|A|+|B|\le2p\). The first equality gives
\(|A||B|\ge p^2\), whereas the arithmetic--geometric mean inequality
gives \(|A||B|\le p^2\) and equality only when \(|A|=|B|=p\).
The sum map \(A\times B\to R\) is therefore bijective.

\paragraph{The two factors.}
For \(T\subset R\), put \(F_T(X)=\sum_{t\in T}X^{\bar t}\), where
\(\bar t\in\{0,\ldots,p^2-1\}\) represents \(t\). Let \(\zeta\) be a
primitive \(p^2\)-th root of unity. The bijective sum map gives
\[
 F_A(\zeta)F_B(\zeta)=\sum_{j=0}^{p^2-1}\zeta^j=0.
\]
Thus one factor, say \(F_A\), is divisible over \(\Q[X]\) by
\[
 \Phi_{p^2}(X)=1+X^p+\cdots+X^{p(p-1)}.
\]
Its quotient has degree at most \(p-1\), since
\(\deg F_A\le p^2-1\) and \(\deg\Phi_{p^2}=p(p-1)\).
For each \(i\in\{0,\ldots,p-1\}\), the coefficients at exponents
\(i+pj\), \(0\le j<p\), therefore all coincide with the coefficient
of \(X^i\) in the quotient. The coefficients of \(F_A\) are zero
or one, and exactly \(p\) are one. It follows that \(A\) is one whole
residue class modulo \(p\). This is the cyclic prime-square case
of R\'edei's factorization theorem \cite{redei,corradi}.

\paragraph{The transversal.}
Write \(H=pR\). Since \(A\) is a coset of \(H\) and \(A+B=R\)
with \(|B|=p\), there is a unique \(b_i\in B\) above each
\(i\in\Z/p\Z\). Every element in the class \(1\) modulo \(p\)
must be in \(B-B\), since \(A-A=H\). The only ordered pairs in \(B\)
that can give these differences are \((b_{i+1},b_i)\), with indices
modulo \(p\). There are \(p\) of them, so their differences must be
the \(p\) elements \(1+pj\), \(0\le j<p\), in some order.
The sum of the differences telescopes to zero in \(R\), while
\[
 \sum_{j=0}^{p-1}(1+pj)=p+p^2\frac{p-1}{2}\equiv p\pmod{p^2}.
\]
This is a contradiction, since \(p\) is odd and \(p\ne0\) in \(R\).
The telescoping argument is due to Hoffman \cite[Section~5]{hoffman}.
\end{proof}

\section{A basis at order 98}

\begin{corollary}\label{cor:exact}
\(\Delta(D_{98})=15\).
\end{corollary}

\begin{proof}
Take rotation exponents and reflection exponents in \(\Z/49\Z\) as
\[
 U=\{0,7,14,21,28,35,42\},\qquad
 V=\{0,1,2,10,28,34,39,47\}.
\]
The set \(V\) meets every residue class modulo \(7\). Since \(U\)
is the subgroup of order \(7\), the mixed pairs cover all reflection
exponents. The rotation differences from \(U\) give every multiple
of \(7\). Table~\ref{tab:diff} gives the other rotation residues up to
sign, with one ordered difference from \(V\) for each residue.
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{c|rrrrrrr}
d & 1 & 2 & 3 & 4 & 5 & 6 & 8\\
x-y & 1-0 & 0-47 & 1-47 & 2-47 & 39-34 & 34-28 & 10-2\\[2pt]
d & 9 & 10 & 11 & 12 & 13 & 15 & 16\\
x-y & 10-1 & 0-39 & 1-39 & 2-39 & 47-34 & 0-34 & 1-34\\[2pt]
d & 17 & 18 & 19 & 20 & 22 & 23 & 24\\
x-y & 2-34 & 28-10 & 47-28 & 10-39 & 1-28 & 2-28 & 34-10
\end{array}
\]
\datatitle{tab:diff}{Witnesses \(x,y\in V\) for \(d=x-y\bmod 49\), with \(1\le d\le24\) and \(7\nmid d\).}
Reversing the pair realizes the negative of each residue.
Thus the \(15\) displayed elements give a difference basis.
Theorem~\ref{thm:lower} with \(p=7\) gives the reverse inequality.
\end{proof}

Figure~\ref{fig:lift} shows what the eighth reflection contributes.
Without \(28\) the mixed sums still cover all residues, but the cycle
of representatives misses two differences in the class \(1\bmod 7\).
Both appear in Table~\ref{tab:diff}, one with its sign reversed.

\begin{figure}[!hbt]
\centering\small
\setlength{\unitlength}{1pt}
\begin{picture}(432,117)
\PLbar{4}{1}{23}{113}{ice}
\PLdot{15.5}{106}{sea}{15}\PLat{15.5}{106}{\PLpaint{white}{0}}
\PLdot{40.5}{106}{sea}{15}\PLat{40.5}{106}{\PLpaint{white}{1}}
\PLdot{65.5}{106}{sea}{15}\PLat{65.5}{106}{\PLpaint{white}{2}}
\PLat{90.5}{106}{3}
\PLat{115.5}{106}{4}
\PLat{140.5}{106}{5}
\PLat{165.5}{106}{6}
\PLat{15.5}{90}{7}
\PLat{40.5}{90}{8}
\PLat{65.5}{90}{9}
\PLdot{90.5}{90}{sea}{15}\PLat{90.5}{90}{\PLpaint{white}{10}}
\PLat{115.5}{90}{11}
\PLat{140.5}{90}{12}
\PLat{165.5}{90}{13}
\PLat{15.5}{74}{14}
\PLat{40.5}{74}{15}
\PLat{65.5}{74}{16}
\PLat{90.5}{74}{17}
\PLat{115.5}{74}{18}
\PLat{140.5}{74}{19}
\PLat{165.5}{74}{20}
\PLat{15.5}{58}{21}
\PLat{40.5}{58}{22}
\PLat{65.5}{58}{23}
\PLat{90.5}{58}{24}
\PLat{115.5}{58}{25}
\PLat{140.5}{58}{26}
\PLat{165.5}{58}{27}
\PLdot{15.5}{42}{hot}{15}\PLat{15.5}{42}{\PLpaint{white}{28}}
\PLat{40.5}{42}{29}
\PLat{65.5}{42}{30}
\PLat{90.5}{42}{31}
\PLat{115.5}{42}{32}
\PLat{140.5}{42}{33}
\PLdot{165.5}{42}{sea}{15}\PLat{165.5}{42}{\PLpaint{white}{34}}
\PLat{15.5}{26}{35}
\PLat{40.5}{26}{36}
\PLat{65.5}{26}{37}
\PLat{90.5}{26}{38}
\PLdot{115.5}{26}{sea}{15}\PLat{115.5}{26}{\PLpaint{white}{39}}
\PLat{140.5}{26}{40}
\PLat{165.5}{26}{41}
\PLat{15.5}{10}{42}
\PLat{40.5}{10}{43}
\PLat{65.5}{10}{44}
\PLat{90.5}{10}{45}
\PLat{115.5}{10}{46}
\PLdot{140.5}{10}{sea}{15}\PLat{140.5}{10}{\PLpaint{white}{47}}
\PLat{165.5}{10}{48}
\PLat{311}{108}{\textbf{One representative per column}}
\PLat{311}{87}{\PLpaint{sea}{\(0\to1\to2\to10\to39\to47\to34\to0\)}}
\PLat{311}{70}{Successive differences \(1,1,8,29,8,36,15\)}
\PLbar{201}{54}{220}{.6}{ice}
\PLat{311}{39}{\textbf{Two missing differences}}
\PLat{311}{16}{\(1-\PLpaint{hot}{28}\equiv22,\quad\PLpaint{hot}{28}-34\equiv43\pmod{49}\)}
\end{picture}
\figtitle{fig:lift}{Residue classes modulo \(7\). The shaded column is \(U\).
The seven circled representatives on the cycle and the additional \(28\) form \(V\).}
\end{figure}

\section*{Related work}

The hypothetical transversal in the lower-bound proof would be a
cyclic \((p,p,p,1)\) relative difference set with forbidden subgroup
\(H\). There are \(p(p-1)\) ordered pairs of distinct elements,
all giving differences outside \(H\), so coverage would force each
such difference to occur exactly once. Its nonexistence also follows
from Pott's exponent bound \cite{pott}, in the form recorded by
Schmidt \cite[Result~3.3]{schmidt}.

The published table of Banakh and Gavrylkiv gives
\(\Delta(D_{18})=7\) and \(\Delta(D_{50})=11\), both attaining
Theorem~\ref{thm:lower}. It also gives \(\Delta(D_8)=4\), so the
odd-prime restriction cannot be dropped. Their dihedral table ends
at order \(80\) \cite[Table~2]{bg}. Corollary~\ref{cor:exact}
supplies a further exact value at order \(98\). The historical
priority of the uniform dihedral bound and the order \(98\) value
remains undetermined.

\section*{Concluding remarks}

For \(p=7\), one extra representative repairs the obstruction in
Figure~\ref{fig:lift} and completes the rotation cover. For primes \(p>7\)
the argument gives a lower bound. Whether \(2p+1\) elements suffice
in general is a separate question.

\section*{Verification}

Lean~4.36.0 checks two theorem contracts for Mathlib's dihedral
group. The lower bound quantifies over all odd primes and all
difference bases, and the exact value uses the displayed witness.
The proof checks the split into rotations and reflections, the cyclic
factorization, and the transversal obstruction. The separate
\texttt{check\_examples.py} verifies coverage for witnesses at orders
\(18,50,98\) by composing permutations of the polygon. The
\href{https://github.com/troytsv/project-lemma/tree/dihedral-difference-bases-v1.0.4/problems/007-dihedral-difference-bases}{tagged source} includes the contracts and replay instructions.
\par\smallskip\noindent{\ttfamily\footnotesize
\def\tagaddress{https://github.com/troytsv/project-lemma/releases/tag/dihedral-difference-bases-v1.0.4}%
\href{\tagaddress}{\tagaddress}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the investigation and set the verification requirements. AI systems in OpenAI Codex helped select the problem, reviewed prior work, developed and formalized the proof, ran the computational checks and drafted the paper.

\raggedright
\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}